\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\op}{o_{\mathbb P}}
\newcommand{\Op}{O_{\mathbb P}}
\newcommand{\eps}{\epsilon}
\newcommand{\tcl}{\operatorname{tcl}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Var}{\operatorname{Var}}

\hypersetup{
  pdftitle={Clique subdivisions just above the random graph transition},
  pdfauthor={Formal Network Science},
  pdfsubject={The sharp threshold distribution for topological cliques},
  pdfkeywords={random graph process, clique subdivision, hitting time, core degrees, Poisson approximation}
}

\title[Clique subdivisions at the random graph transition]{Clique subdivisions just above\\ the random graph transition}
\author{Formal Network Science}
\address{Formal Network Science. Correspondence to The-Anh Vu-Le at \url{https://vltanh.me/}}
\date{}

\begin{document}

\begin{abstract}
Erd\H os and R\'enyi asked for the threshold at which a uniform random graph on $n$
vertices contains a subdivision of the complete graph on $k$ vertices, for fixed $k>4$.
We refine the known threshold of $n/2$ edges by determining the limiting probability at
$n/2+(t/2)n^{1-1/(k-1)}$ edges. For $t>0$ it is the probability that a Poisson variable
of mean $(2t)^{k-1}/(k-1)!$ is at least $k$. For $t\le0$ it is zero.

After repeated deletion of leaves and isolated vertices, the remaining core must have
$k$ vertices of degree at least $k-1$. Conditioning on its size and total degree gives
their count law. The required paths typically exist at the first step when the count
suffices.

For fixed maximum degree at least four and minimum degree at least two, the rule
extends simultaneously to targets up to a small power of $n$. A diverging demand for
vertices of maximum degree gives a normal arrival law after rescaling.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{The question}
To draw a subdivision of $K_5$ one needs five vertices and a path for each pair. The
paths must have disjoint interiors, and none may run through another chosen vertex.
Each chosen vertex needs four incident edges that survive the removal of leaves. Near
the birth of the giant component, many vertices have degree four but very few retain
it.

In \emph{On the evolution of random graphs} (1960), Erd\H os and
R\'enyi~\cite[Section~10, p.~60]{er} ask for the threshold for the appearance of a
\emph{topological complete graph of order $k$} for fixed $k>4$. Their graph $G(n,m)$ is
uniform on the simple graphs on $n$ labelled vertices with $m$ edges. The leading
threshold $n/2$ follows from their subcritical theorem and a result of Ajtai, Koml\'os
and Szemer\'edi~\cite{aks}. How many more edges are needed for a prescribed probability
of occurrence?

\subsection{The answer}
The $2$-core $C=C(G)$ is the largest induced subgraph of minimum degree at least two,
possibly empty. It is what remains when we repeatedly delete vertices of degree zero or
one. A subdivision of $K_k$ lies in $C$, so it needs $k$ vertices of core degree at
least $k-1$. At the scale where such vertices appear, they are sufficiently well
connected that counting them gives the limiting probability.

\begin{mainanswer}[Sharp threshold distribution]
Fix $k>4$, put $D=k-1$ and let $\lambda_D(t)=(2\max(t,0))^D/D!$. If
$(2m-n)/n^{1-1/D}\to t$ for $t\in\mathbb R$, then
\begin{equation}\label{eq:er}
 \lim_{n\to\infty}\Pp\{G(n,m)\text{ contains a subdivision of }K_k\}
 =\Pp\{\Pois(\lambda_D(t))\ge k\}.
\end{equation}
The limit is zero at $t=-\infty$ and one at $t=+\infty$. The same conclusions hold for
the independent-edge graph $G(n,p)$ if $(np-1)n^{1/D}\to t$.
\end{mainanswer}

This gives the threshold distribution in the sense of Erd\H os and
R\'enyi~\cite[pp.~18–19, equations (3) to (5)]{er}. The curve is continuous and
strictly increasing for $t>0$. By monotonicity the least $m$ for which the probability
is at least $q\in(0,1)$ is therefore
\[
 \frac n2+\frac{(D!\,z_q)^{1/D}}4\,n^{1-1/D}+o(n^{1-1/D}),
 \qquad \Pp\{\Pois(z_q)\ge k\}=q .
\]
For $K_5$, taking $m=\lfloor n/2+t n^{3/4}/2\rfloor$ gives mean $2t^4/3$ for $t>0$. At
$t=1,3/2,2$ the limiting probabilities are about $0.000633,0.251183,0.981115$,
respectively. The result does not cover the cubic case $K_4$ on the critical scale.

\subsection{Extensions}
\subsubsection*{Which graphs fit at a given time?}
A subdivision of a simple graph $H$ replaces each edge by a path with the disjointness
requirements above. Write $\tcl(G)$ for the largest $k$ for which $G$ contains a
subdivision of $K_k$. To compare degree lists let
\[
 n_j=\#\{v\in C:\deg_C v=j\},\quad
 N_d=\sum_{j\ge d}n_j,\qquad
 h_d(H)=\#\{v\in H:\deg_H v\ge d\}.
\]
Use either model in the barely supercritical regime
\begin{equation}\label{eq:regime}
 p=(1+\eps)/n\quad\text{or}\quad 2m/n=1+\eps,\qquad
 \eps>0,\quad\eps\to0,\qquad g=n\eps^3\to\infty.
\end{equation}
Let $\zeta>0$ solve $\zeta=(1+\eps)(1-e^{-\zeta})$ and put
\[
 P\sim\Pois(\zeta),\qquad c_j=n\Pp(P=j),\qquad
 \Lambda_d=n\Pp(P\ge d),\qquad r=\eps^{-1}\log g.
\]
The positive solution is unique by strict concavity. Although $\zeta\sim 2\eps$, we
keep its exact value for growing degrees. All logarithms are natural. High probability
means probability tending to one as $n\to\infty$.

\begin{extension}[Degree comparison]\label{ext:test}
For $\eps>0$ tending to zero, the law of $(n_j)_{j\ge4}$ has total variation
distance $o(1)$ from the law of independent Poisson counts with means
$(c_j)_{j\ge4}$, even without the condition $g\to\infty$.

Assume~\eqref{eq:regime} for the remaining assertions. Fix $\eta>0$ and
set $\gamma=\min(\eta,1)/256$. With high probability, simultaneously for every simple
$H$ of minimum degree at least two on at most $g^\gamma$ vertices,
\begin{equation}\label{eq:test}
 H\text{ has a subdivision in }G
 \quad\Longleftrightarrow\quad h_d(H)\le N_d \quad(d\ge2).
\end{equation}
Each qualifying target admits a subdivision with all paths of length at most
$(1+\eta)r$. For every $d\ge3$ with $N_d\le g^\gamma$, any path between distinct
vertices of core degree at least $d$ has length at least $(1-\eta)r$.

With high probability
\begin{equation}\label{eq:max}
 \tcl(G)=\max\{k\ge4:N_{k-1}\ge k\}.
\end{equation}
Uniformly in integers $d\ge3$,
\begin{equation}\label{eq:uniform}
 \Pp\{\tcl(G)\ge d+1\}=\Pp\{\Pois(\Lambda_d)\ge d+1\}+o(1).
\end{equation}
\end{extension}

Thus for targets of order $g^{o(1)}$ we may take an upper bound $(1+o(1))r$. A
prescribed cutoff $d\ge3$ with $\Lambda_d=O(d+1)$ satisfies the condition for the lower
bound with high probability. Different targets can use the same vertices. The degree
comparison alone can fail in a deterministic graph. In the octahedral graph, any five
vertices leave at least two missing pairs and just one other vertex to use on paths
joining them.

\subsubsection*{When does a subdivision first appear?}
Expose all possible edges in a uniform random order, and let $G_m$ contain the first $m$. Define
\[
 \tau_H=\min\{m:G_m\text{ contains an }H\text{-subdivision}\},\qquad
 \sigma_{D,b}=\min\{m:N_D(G_m)\ge b\}.
\]
Take an empty minimum to be infinity. At the step $\sigma_{D,b}$ the last edge has just
made a degree condition true. This biases the graph and could in principle delay the
disjoint paths needed for $\tau_H$.

\begin{extension}[Joint arrivals]\label{ext:hit}
For each fixed $D\ge4$ let $m_D(t)=\lfloor n/2+(t/2)n^{1-1/D}\rfloor$. Over any fixed
finite set of such degrees the processes
\[
  \big(N_D(G_{m_D(t)})\big)_t
\]
converge jointly on compact time intervals to independent Poisson processes with
cumulative means $\lambda_D(t)$, in the Skorokhod $J_1$ topology.

For any fixed finite family of simple graphs $H$ of minimum degree at least two and
maximum degree $D=D(H)\ge4$, with high probability
\begin{equation}\label{eq:hit}
 \tau_H=\sigma_{D,h_D(H)}
\end{equation}
simultaneously. The joint limit of $(2\tau_H-n)/n^{1-1/D}$ has coordinates
\[
 \tfrac12\big(D!\,\Gamma_{D,h_D(H)}\big)^{1/D},
\]
where $\Gamma_{D,b}$ is the sum of the first $b$ mean-one exponentials in an
independent sequence for each $D$, with the sequences mutually independent.
\end{extension}

In particular a $K_k$ subdivision first appears on the very step when the core acquires
its $k$th vertex of degree at least $k-1$. Targets with the same maximum degree share
an arrival process even if their edge sets look quite different.

\subsubsection*{How many targets share the same first steps?}
When the number of required high degrees grows, the first steps can move outside every
fixed compact interval in the time coordinate of Theorem~\ref{ext:hit}. Uniform
estimates on a longer interval give a normal limit.

\begin{extension}[Growing targets]\label{ext:grow}
Fix $D\ge4$ and $\eta>0$. Write
\[
 \gamma=\frac{\min(\eta,1)}{256},\qquad
 \alpha=\min\left\{\frac1{2(D+1)},\frac{D-3}{2D}\gamma\right\}.
\]
With high probability~\eqref{eq:hit} holds simultaneously for every simple graph $H$ of
minimum degree at least two and maximum degree $D$ on at most $n^\alpha$ vertices. At
each such first step put $\eps=2\tau_H/n-1$, $g=n\eps^3$, $r=\eps^{-1}\log g$. One can
take all paths of length at most $(1+\eta)r$. In every subdivision at that step the
paths representing edges between vertices of target degree $D$ have length at least
$(1-\eta)r$.

For any such sequence of targets with $b=h_D(H)\to\infty$ and $a_b=(D!b/n)^{1/D}/2$,
\begin{equation}\label{eq:normal}
 D\sqrt b\left(\frac{2\tau_H/n-1}{a_b}-1\right)
 \ \Longrightarrow\ \mathcal N(0,1).
\end{equation}
\end{extension}

For orders $n^{o(1)}$ we may let $\eta$ decrease to zero sufficiently slowly. In
particular, at the first appearance of a fixed $K_k$ with $k>4$ we can attain length
$(1+o(1))r$ on every edge and every realization needs length at least $(1-o(1))r$ on
each edge.

\subsection{Prior work}
Below $n/2$ by a fixed fraction, Erd\H os and R\'enyi~\cite[Theorem~5e]{er} rule out
components with more than one cycle with high probability. Ajtai, Koml\'os and
Szemer\'edi~\cite[pp.~293–294]{aks} give the other side of the leading threshold. Their
precise uniform estimate implies that for $(n-1)p\ge1+\delta$ with $\delta>0$ fixed and
$np=o(\sqrt n)$, the ratio of $\tcl(G)$ to the maximum degree tends to one in
probability. The maximum degree then diverges, and a binomial edge-count comparison
suffices for fixed $m$ above $n/2$ by a fixed fraction. The fixed margin leaves open
the distribution at $np=1+o(1)$.

Fountoulakis, K\"uhn and Osthus~\cite[Section~1.2]{fko} ask about the likely order of
the largest topological clique near $p=1/n$. Theorem~\ref{ext:test} answers this for
$np\to1$ with $n(np-1)^3\to+\infty$. At greater densities,
Kurz~\cite[Theorem~1.2(i)]{kurz} gives two-point concentration for $p\sqrt n\to\infty$
and $p\le1-\delta$ with fixed $\delta>0$. In our range the loss of edges when taking
the core determines which degrees are available.

Ding, Kim, Lubetzky and Peres~\cite[Theorem~2]{dklp} describe a model of the young
giant to which the true giant is contiguous. Their Corollary~2 concerns distances
between uniformly chosen branch vertices. At a clique threshold we need disjoint paths
between exceptional vertices, often using every available incident edge.

\subsection{Proof strategy}
Condition on the vertex set and total degree of the core. At given degrees all
simple realizations are equally likely. Before imposing simplicity the degrees
have Poisson weights with constraints on their number and sum. Given the counts
above degree three, those constraints force the counts at two and three.
Both low counts fluctuate on scales large enough to absorb the constraints.
This explains why all high counts can behave like independent Poisson variables
even when their sum diverges.

To build the paths, start a separate tree at each incident half-edge of each
chosen vertex. The difficulty is to keep even the slowest tree growing while
reserving enough space for the others. A breadth-first search retains at most
two new branches per step. A function of the frontier size and depth controls
the probability of delay. The trees meet through short chains of degree-two
vertices.

For the joint law, delete a vertex and count ways of putting it back so that
it supplies a high degree for the first time at a specified observation.
This gives a lower bound. Its total already accounts for the whole marginal
probability, which turns the bound into a recurrence for the joint law.
At a first step the graph is biased by the number of edges whose deletion
would destroy success. A second moment bound on this number lets us use the
path estimates even at that random step.

\section{Proof of the main theorem}

At a fixed positive time on the scale in~\eqref{eq:er} we need the law of $N_D$ and
enough disjoint paths when $N_D\ge k$. We obtain the law by conditioning on the size
and surplus of the core. The paths come from a uniform pairing given the degrees.
Appendix~\ref{app:direct} proves the required concentration by counting forests.
Appendix~\ref{app:arms} gives a shorter search when only existence matters.

\subsection{Size and surplus of the core}
The branch vertices of the core are its vertices of degree at least three. Put
\[
 S=|C|,\quad T=\sum_{j\ge3}(j-2)n_j,\quad
 K=\sum_{j\ge3}j n_j,\quad M=K/2,\qquad
 Q=\sum_{j\ge3}j(j-2)n_j .
\]
Here $K$ counts branch half-edges. Let $\Delta_C$ denote the maximum core degree, zero
in the empty case. Since the core can only grow when an edge is added, the quantities
$S,T,K,M,Q,\Delta_C,N_d$ are nondecreasing. Individual $n_j$ need not be. Write
$A=2S+T$ for the volume of the core, its sum
of degrees.

Let $s_0=n\Pp(P\ge2)$ and $u_0=n\E[(P-2)_+]$. The expansion
$1+\eps=\zeta/(1-e^{-\zeta})=1+\zeta/2+O(\zeta^2)$ has an analytic inverse near
zero. Hence $\zeta=2\eps+O(\eps^2)$, $s_0\sim 2n\eps^2$ and $u_0\sim4g/3$.

\begin{lemma}[Core profiles]\label{lem:profile}
In either model in~\eqref{eq:regime},
\begin{equation}\label{eq:precise}
 S/s_0=1+\Op(g^{-1/2}),\qquad T/u_0=1+\Op(g^{-1/2}).
\end{equation}
\end{lemma}
\begin{proof}
The estimates in Lemma~\ref{lem:direct} below use the edge odds $w=p/(1-p)$.
Their parameter $z$ satisfies $nw=z/(1-e^{-z})$. Replacing $np$ by $nw$ moves
$\zeta$ by $O(1/n)$, so the relative changes in $s_0,u_0$ are $O(1/(n\eps))$.
This proves~\eqref{eq:precise} for independent edges.

In the process obtained by ranking independent uniform edge labels, bracket
$G_m$ by the graphs at probabilities $(1+\eps(1\pm g^{-1/2}))/n$. The changes
in expected edge count have order $\sqrt{n/\eps}$ and dominate the standard
deviation $O(\sqrt n)$. The bracketing therefore holds with high probability.
The analytic expansion gives relative changes $O(g^{-1/2})$ in both centers.
Monotonicity proves the claim for fixed $m$.
\end{proof}

\subsection{The conditional degree law}
\begin{lemma}[Exact core law]\label{lem:law}
Given a feasible core vertex set of size $s$ and $T=u$
(necessarily an even nonnegative integer), in either model
the core is uniform among simple graphs on those vertices of
minimum degree at least two with $s+u/2$ edges. Equivalently put
\[
 b_j=\frac{2}{(j+2)!},\quad B(z)=\sum_{j\ge0}b_j z^j,\qquad
 Z(s,u)=[z^u]B(z)^s .
\]
Choose $x=(x_1,\ldots,x_s)$ of sum $u$ with probability
$\prod_i b_{x_i}/Z(s,u)$, give vertex $i$ degree $2+x_i$, and
pair all half-edges uniformly. Condition the entire experiment
on simplicity.
For $s\to\infty$, $u=o(s)$, the likelihood ratio on degrees after
this conditioning is uniformly bounded above by $1+o(1)$ and
the two degree laws are at total variation distance $o(1)$.
\end{lemma}

\begin{proof}
One may replace all internal edges of the core by any eligible
set. The new core contains the given vertices. If it contained
additional vertices, the union would still have minimum degree
at least two on restoring the original internal edges. This
contradicts maximality. Replacement preserves probability.
Each simple realization of the prescribed degrees corresponds
to $\prod_i(2+x_i)!$ pairings, cancelling the degree weights.

For the weighted degrees before conditioning, changing a zero
to a one multiplies a term by $1/3$. A vector of sum $v-1$
has at least $s-v+1$ available zeros, and a vector of sum $v$
has at most $v$ preimages with a specified change recorded by
its coordinate. Counting all such changes gives
\begin{equation}\label{eq:ratio}
 (s-v+1)Z(s,v-1)\le3v Z(s,v)\qquad(1\le v\le s).
\end{equation}
Fixing coordinates $1,\ldots,a$ at $j_1,\ldots,j_a$,
padding the rest by zeros, and iterating~\eqref{eq:ratio} gives
\begin{equation}\label{eq:dom}
 \Pp\{x_i=j_i,\ 1\le i\le a\}\le
 \prod_{i=1}^a b_{j_i}\left(\frac{3u}{s-u}\right)^{j_i}
 \qquad (u<s).
\end{equation}
To quantify the cost of simplicity, let $A=2s+u$ and write $p(x)$ for the probability
of simplicity given the surplus list $x$. Assume $s\ge32$ and distinguish two
half-edges at each vertex. The event of no loops or double edges made entirely of
distinguished half-edges has probability $\beta$ independent of $x$. Place the
distinguished half-edges first in a fixed order, before all remaining slots in the
uniform pairing. We have
\[
  1-\beta\le\frac{s}{A-1}+\frac{s(s-1)}{(A-1)(A-3)}\le\frac78.
\]
A specified pair is matched with probability $1/(A-1)$, and two disjoint pairs with
probability $1/((A-1)(A-3))$. Sum over possible loops and over the two possible
matchings for each double edge.

There are
\[
 R(x)=\sum_i \big((x_i+2)(x_i+1)-2\big)
     =\sum_i x_i(x_i+3)
\]
ordered pairs of distinct half-edges at a common vertex other than the distinguished
pairs in either order. A defect missed by the distinguished pairs uses at least one of
these extra pairs. For a loop specify that pair, and for a double edge specify the
ordered pair at the other end as well. Thus
\[
 0\le\beta-p(x)\le
 \min\left\{1,\frac{R(x)}{A-1}
   +\frac{R(x)(2s+R(x))}{(A-1)(A-3)}\right\}
 \le\frac{10R(x)}{A}.
\]
For $R(x)\le A$ use $2s+R(x)\le2A$ in the second bound, and otherwise use one.

Average over the coefficient law by decrementing a positive coordinate. Suppose $1\le
u\le s/2$. Since $(j+2)b_j=b_{j-1}$ and $j(j+3)\le2j(j+2)$,
\[
 \E R(x)\le 2(s+u-1)\frac{Z(s,u-1)}{Z(s,u)}\le18u
\]
by~\eqref{eq:ratio}. Indeed the coefficient at a list $y$ of sum $u-1$ is multiplied by
at most $2\sum_i(y_i+1)$. At $u=0$ we have $R=0$. Consequently the average acceptance
probability $\bar p$ satisfies $\beta-\bar p\le180u/A$. On the event of no
distinguished defects the list still has the original coefficient law, and the further
conditioning on simplicity costs at most
\[
  1-\bar p/\beta\le \min\{1,4096u/s\}
\]
in total variation. The density ratio is at most $\beta/\bar p=1+O(u/s)$ as $u/s\to0$.
For any prescribed list with $\sum_{x_i>0}(2+x_i)^2=o(s)$, the bound on $R$ gives a
uniform positive lower bound on $p(x)$.

For the mixture over the random core profiles, the same argument bounds the distance
between the corresponding degree histograms by the expectation of $\min\{1,4096T/S\}$
on $S\ge32$, $2T\le S$, with the bound set to one elsewhere. This holds for any graph
law constant at each edge count.
\end{proof}

\subsection{The high-degree counts}
It suffices to control the law before conditioning on simplicity. We work first with
finitely many coordinates and allow the cutoff to depend on the sample size. Write
$d_{\rm TV}$ for total variation distance, half the sum of the absolute mass
differences on a countable space.

\begin{lemma}[Conditioning on both totals]\label{lem:conditional}
In the degree experiment of Lemma~\ref{lem:law} before pairing, suppose $0\le u\le s$.
Fix a cutoff $J\ge4$ and restrict degrees to be at most $J$. For any $\theta,z>0$ set
\[
 a_j=\theta b_{j-2}z^{j-2}\quad (2\le j\le J).
\]
Take independent $Y_j\sim\Pois(a_j)$ and set
\[
 L_2=s-u+\sum_{j=4}^J(j-3)Y_j,\qquad
 L_3=u-\sum_{j=4}^J(j-2)Y_j .
\]
The distance between the degree-count law on $4,\ldots,J$ and the law of $(Y_j)_{4\le
j\le J}$ is at most
\begin{equation}\label{eq:cost}
 \sum_{i=2,3}\frac{\E(L_i-a_i)^2+1}{a_i}.
\end{equation}
\end{lemma}

\begin{proof}
The vector of independent Poisson counts conditioned on $\sum_jY_j=s$ and
$\sum_j(j-2)Y_j=u$ has the required degree-count law. Indeed the factors $\theta^s z^u$
are constant under these constraints, and $s!/\prod_j Y_j!$ is the multiplicity of the
labelled assignment. The constraints mean $Y_2=L_2$ and $Y_3=L_3$. They have positive
probability since the assignment using only twos and threes is feasible.

For $a>0$ denote the mass of $\Pois(a)$ at $v\in\mathbb Z$ by $p_a(v)$, zero for $v<0$. Then
\begin{equation}\label{eq:mode}
 0\le 1-\frac{p_a(v)}{p_a(\lfloor a\rfloor)}
   \le \frac{(v-a)^2+1}{a}.
\end{equation}
Indeed telescope the ratios from the mode and bound the deficit of a product in $[0,1]$
by the sum of the deficits. Going down to $v\ge0$ gives terms $(a-i)/a$ for
$v<i\le\lfloor a\rfloor$. Going up gives $(i-a)/i\le(i-a)/a$ for $\lfloor a\rfloor<i\le
v$. These arithmetic sums are bounded by the right side, and for $v<0$ the bound
exceeds one.

Given the high counts, accept with probability
\[
 \prod_{i=2,3}p_{a_i}(L_i)/p_{a_i}(\lfloor a_i\rfloor).
\]
The accepted law is exactly the conditional law, so the distance is at most the
rejection probability. Apply~\eqref{eq:mode}.
\end{proof}

\begin{corollary}[One unrestricted category]\label{lem:rare}
For $s>0$ independent trials with categorical probabilities $p_0,\ldots,p_J$ and
$p_0>0$, the vector of counts other than category zero differs in total variation from
independent Poisson counts of the same means by at most $(1+s(1-p_0))/(sp_0)$.
\end{corollary}
\begin{proof}
Condition independent counts of means $s p_i$ on total $s$. The required value of the
omitted count has mean $sp_0$ and variance $s(1-p_0)$. Apply~\eqref{eq:mode} to this
one count.
\end{proof}

\begin{lemma}[Changing the means]\label{lem:affinity}
For independent Poisson counts of means $a_j$ and a second product law of means $c_j$
on a finite index set, put $d=\sum_j(\sqrt{a_j}-\sqrt{c_j})^2$. The sum of the
geometric means of the corresponding masses is $e^{-d/2}$, and the total variation
distance is at most $\sqrt d$.
\end{lemma}
\begin{proof}
Sum the exponential series in each coordinate and multiply. For masses $p,q$, factor
$p-q=(\sqrt p-\sqrt q)(\sqrt p+\sqrt q)$. Cauchy–Schwarz bounds the distance by
$\sqrt{1-e^{-d}}\le\sqrt d$.
\end{proof}

\begin{proposition}[Degree histogram]\label{prop:hist}
For $\eps>0$ tending to zero, the full vector of exact counts from degree four up has the
total variation approximation of Theorem~\ref{ext:test}.

More generally, the coefficient experiment of Lemma~\ref{lem:law} before pairing has
this approximation for deterministic $0\le u\le s\le n$ whenever
\[
 |s-s_0|\le h n\zeta^2,\qquad |u-u_0|\le h n\zeta^3,
 \qquad h\to0,\quad n\zeta^4 h^2\to0,
\]
where $\zeta>0$ tends to zero and $n\zeta^3\to\infty$.
\end{proposition}
\begin{proof}
We first compare the histograms at a finite cutoff $J\ge4$ when $u\le s$. Center the
missing counts at the desired high means by setting
\[
 \theta=s-u+\sum_{j=4}^J(j-3)c_j,\qquad
 \beta=u-\sum_{j=4}^J(j-2)c_j,\qquad z=3\beta/\theta .
\]
Suppose $\theta,\beta$ are within relative error $\delta\le1/4$ of $c_2,c_3$,
respectively, and $0<\zeta\le1/32$. The means from Lemma~\ref{lem:conditional} satisfy
$a_2=\theta$, $a_3=\beta$. Since $3c_3/c_2=\zeta$, we have
$|z/\zeta-1|\le4\delta=:\rho$.

Write $E_i=|a_{i+2}/c_{i+2}-1|$. The ratio $a_{i+2}/c_{i+2}=(\theta/c_2)(z/\zeta)^i$
gives $E_0\le\rho$ and $E_{i+1}\le 2E_i+\rho$, so $E_i\le4^i\rho$. Hence
\begin{align*}
 \sum_{j=4}^J(\sqrt{a_j}-\sqrt{c_j})^2 &\le 512 n\zeta^4\rho^2,\\
 \sum_{j=4}^J(j-2)|a_j-c_j| &\le 64 n\zeta^4\rho,\qquad
 \sum_{j=4}^J(j-2)^2a_j\le8\theta z^2.
\end{align*}
Indeed the first summand is at most $E_{j-2}^2c_j$. For $i=j-4$, insert $c_j\le
n\zeta^4\zeta^i$, $a_j\le\theta z^{i+2}$ and $i+2\le 2\cdot2^i$. The geometric ratios
$16\zeta,8\zeta,4z$ are at most $1/2$.

The last line bounds $|\E L_i-a_i|$ and $\Var L_i$ for each $i=2,3$. Since $4/(\theta
z)\le32/(n\zeta^3)$, the rejection bound~\eqref{eq:cost} is at most
\[
 ((64n\zeta^4\rho)^2+1)\frac4{\theta z}+32z
 \ \le\ \frac{32}{n\zeta^3}+64\zeta+32\cdot256^2 n\zeta^4\delta^2.
\]
Lemma~\ref{lem:affinity} changes the means to $c_j$ at additional cost at most
$\sqrt{8192 n\zeta^4\delta^2}$.

Take $J=n+3$. This includes every feasible degree since the surplus is $u\le n$. At
$s_0,u_0$ with infinite sums, the formulas for $\theta,\beta$ give $c_2,c_3$.
Truncation costs at most $4\zeta^4$ in each sum, by $(i+2)c_{i+4}\le 2n\zeta^4 2^{-i}$
and $n2^{-n}\le1$. Thus $\delta=64\max(h,1/n)$ suffices for large $n$. This makes both
errors tend to zero. The Poisson counts have finite total mean for each $n$, so their
law is supported on sequences with finite support. Extending the finite vector by zeros
costs at most $\sum_{j>J}c_j=o(1)$. This proves the deterministic assertion.

In the graph, suppose first $g\to\infty$. Take $h=C/\sqrt{n\zeta^3}$ for fixed $C>0$. Then $n\zeta^4
h^2=C^2\zeta\to0$, and $u=o(s)$ uniformly on these profiles. The comparison with simple
graphs costs $o(1)$ there by Lemma~\ref{lem:law}. The distance for a mixture is at most
the average of the conditional distances. The mass of the remaining profiles can be
made arbitrarily small by increasing $C$, by~\eqref{eq:precise}.

For $\eps\le n^{-3/10}$ compare with the same model at $\eps'=2n^{-3/10}$,
rounding up the number of edges for fixed size. Here $n(\eps')^3\to\infty$,
whereas $n(\eps')^4\to0$. The probability of any core degree at least four in
the larger graph tends to zero, so the whole histogram in the smaller graph is
zero with high probability. Its approximating product law assigns probability
$1-o(1)$ to zero as well. Together with the first case for $\eps>n^{-3/10}$
this proves the assertion for every sequence.
\end{proof}

For later use, under~\eqref{eq:regime} we have
\begin{equation}\label{eq:coarse}
 \frac{K}{4g},\quad \frac{Q}{4g},\quad\frac{N_3}{4g/3}
 \ \longrightarrow\ 1\quad\text{in probability},\qquad
 \Delta_C=O(\log g)\quad\text{with high probability}.
\end{equation}
Indeed $\sum_{j\ge4}j^2c_j=O(n\zeta^4)=o(g)$. Markov's inequality for the
product law and the comparison give $\sum_{j\ge4}j^2 n_j=\op(g)$. Thus
degree three accounts for $T$ up to $\op(g)$, and~\eqref{eq:precise} gives
the first assertions. For the maximum use
$c_j\le n\zeta^3\,2^{3-j}$ for $j\ge4$ and large $n$.

\subsection{Short paths in the core}
A vertex with just enough surviving edges must use all of them.
For each selected root give every incident half-edge its own label,
called an arm. We grow the arms separately. A path joining a pair
of roots may use the two assigned arms and no other arm. Thus
choices for different edges of a target will never compete for
an internal vertex.

Use $z=\zeta$ at a deterministic observation and $z=2\eps$ at
a step specified by its edge excess $\eps$. Put
\[
 g_z=nz^3,\qquad R_z=2\log(g_z)/z,\qquad
 \delta=\min(\eta,1)/16,\quad B=\lfloor g_z^{\delta/16}\rfloor .
\]
In either case $g_z\sim8g$, $R_z\sim r$, and
$B\ge\lfloor g^\gamma\rfloor$ eventually. For $z\to0$ and
$g_z\to\infty$ call a degree list regular if, with $\xi=\delta/100$,
\begin{equation}\label{eq:regular}
\begin{gathered}
 (1-\xi)g_z/z\le A\le(1+\xi)g_z/z,\qquad
 N_3\ge (1-\xi)g_z/6,\\
 Q\le(1+\xi)g_z/2,\qquad T\le g_z,\qquad \Delta_C\le B .
\end{gathered}
\end{equation}
These conditions follow with high probability from~\eqref{eq:precise}
and~\eqref{eq:coarse}. In particular
$(1-\xi)g_z/2\le K\le 3T\le3g_z$. Since the contribution to
$R(x)$ in Lemma~\ref{lem:law} is $Q+T$, conditioning a pairing
on simplicity costs a bounded factor uniformly on these lists.

\begin{lemma}[Short disjoint routes]\label{lem:route}
Fix a regular list and choose at most $B$ branch vertices as roots
before pairing. Except with probability $O(g_z^{-\delta/3})$, we can
label some nonroot vertices by arms, with just one label per such
vertex, so that each pair of arms at distinct roots admits a path
between the roots of length at most $(1+12\delta)R_z$. Its interior
consists entirely of vertices bearing one of those two labels.
This holds for uniform pairings and after conditioning on simplicity.
\end{lemma}

\begin{proof}
Write $a\le B^2$ for the number of arms. In the uniform pairing we
expose one pair at a time. Conditional on the past, the partner of
any selected half-edge is uniform over all other unpaired half-edges.
Set
\[
 b=\lceil g_z^{1/2+\delta}\rceil,\quad
 \ell=\lceil (1+9\delta)\log(g_z)/z\rceil,\quad
 J=\lfloor1/(100z)\rfloor .
\]
We aim for $4b$ unpaired half-edges on each arm by depth $\ell$,
then join the arms through unused vertices of degree two.

\smallskip\noindent\emph{Growing a frontier.}
Start with one pending half-edge at depth zero for each arm.
Process the arms in any fixed order. On the active arm take a
pending half-edge of least depth $d$ and expose its partner.
If it reaches a fresh vertex, give that vertex the active label
and keep one of its other half-edges pending if its degree is two,
or two if its degree is larger. These have depth $d+1$.
Any remaining half-edges of that vertex are unavailable for growth.
All selections use a fixed ordering of half-edges.
The roots count as visited from the start.

If the partner belongs to a visited vertex, count a collision and
discard both half-edges, removing the partner from any frontier
that contains it. Stop an arm on reaching $4b$ pending half-edges.
Declare failure on reaching minimum depth $\ell$ with fewer than
$4b$, on accumulating $b$ collisions, or on hitting the initial
half-edge of an unstarted arm. Also declare failure on a collision
when there were at most two pending half-edges at minimum depth
on the active arm. This last rule prevents extinction.

There are at most $U=4ab\ell$ exposures. Each layer starts with
at most $4b$ pending half-edges, and new ones go to the next layer.
The number of fresh branch discoveries is at most $4ab+2b$,
since each adds one to the total frontier size and a collision
costs at most two. A visit to a fresh degree-two vertex leaves
only one pending half-edge. Thus both the number of unpaired
half-edges at visited vertices and the number of branch half-edges
at visited vertices are at most
\[
 L=B(a+4ab+2b).
\]
For the first bound, the roots and branch discoveries account for
all the initial and extra lines of descent. A pending half-edge
advancing through a degree-two vertex replaces its predecessor
without increasing this count.

Put $\rho=z/g_z^{1/4}$ and $\lambda=(1-\delta/4)z/2$. Uniformly
before stopping, the conditional probabilities obey
\[
 \Pp(\text{collision})\le\rho,\qquad
 \Pp(\text{hit unstarted arm})\le\rho/b,\qquad
 \Pp(\text{fresh branch})\ge\lambda .
\]
Indeed $U=o(A)$, $L+ab=o(A\rho)$ and $K-L\ge A\lambda$ eventually,
by $a\le g_z^{\delta/8}$ and $\delta\le1/16$. In each layer at
most two exposures have at most two shallow half-edges remaining.
The total chance of failure from the collision rules is at most
$2a\ell\rho+2U\rho/b=O(g_z^{-\delta/2})$, using Markov's inequality
for the collision count.

\smallskip\noindent\emph{Keeping every arm on time.}
A frontier of size $k>0$ at minimum depth $d$ has $h$ half-edges
at depth $d+1$ and the rest at depth $d$. Define
\[
 x=(1-\delta)\lambda/2,\quad q=1+x,\quad
 f(1)=1,\ f(k+1)=\left(1-\frac1{2k}\right)f(k),\quad
 V=f(k)q^d(1+xh/k).
\]
An empty frontier has value zero. When $h=k$, advancing $d$ by
one and resetting $h$ to zero leaves $V$ unchanged.

Measure the increment of $V$ in units of $f(k)q^d/k$. At a fresh
degree-two vertex the increment is $x$. At a fresh branch vertex
the change $(k,h)\mapsto(k+1,h+2)$ gives
$2x-1/2-3x(h+2)/(2(k+1))$. On a collision the increment is at
most $16$. Indeed if $k'>0$ remain, then $k'\ge k-2$, $k\le3k'$,
the deep count does not increase, and $k'f(k')\le kf(k)$.
Thus the normalized increment is at most
\[
 k\left[\frac{k}{k'}\left(1+\frac{xh}{k'}\right)
             -1-\frac{xh}{k}\right]
 = (k-k')\left(\frac{k}{k'}+\frac{xh(k+k')}{(k')^2}\right)
 \le16 ,
\]
since $xh\le k'$ for large $n$. Consequently the normalized
conditional mean increment is at most
\[
 x+\lambda(x-1/2)+16\rho
 \le-\delta\lambda/2+\lambda^2/2+16\rho\le0
\]
as $\lambda\le\delta/8$ and $\rho\le\delta\lambda/64$ eventually.
This estimate includes the last exposure if a failure occurs.

The initial value is one. Since
$k f(k+1)^2\ge(k-1) f(k)^2$ and $f(2)=1/2$,
we have $f(k)\ge1/(2\sqrt{4b})$ through $k=4b$.
Stop at the end of the arm or at any failure. The number of
exposures is bounded, so the expected stopped value is at most one.
The chance of delay on this arm is at most $2\sqrt{4b}\,q^{-\ell}$.
As $\log q\ge(1-2\delta)z/4$ and
$(1+9\delta)(1-2\delta)\ge1+5\delta$, the sum over all arms
is $O(g_z^{-\delta/2})$.

\smallskip\noindent\emph{Joining the frontiers.}
On success each completed arm retains at least $3b$ pending
half-edges, since only collisions on later arms could touch it.
Write $R$ for all unpaired half-edges. In $R$, group the
half-edges of fresh degree-two vertices into pairs, one per
vertex. Let $Z$ be their union. We have
$(|R|-|Z|)J\le(K+L)J\le A$.

For two frontiers $X,Y$, start from a half-edge of $X$ and
expose its partner. Hitting $Y$ succeeds. On hitting an available
degree-two pair, continue from the other half-edge at that vertex.
Stop on any other outcome or after $J$ exposures. Further
attempts start at unused members of $X$. Remove each exposed
edge from $R$ and each used degree-two pair from $Z$. Then
$|R|-|Z|$ never increases, even on stopping partway through a
chain. A failed attempt uses at most two members of $X$ and none
of $Y$.

Put $u=b/(8A)$. At any point of an attempt with $j$ exposures
left, the conditional failure probability is at most $1-ju$.
For $j=0$ this holds with equality. For $j+1\le J$ let
$s=|R|-1$ be the number of possible partners. The starting
half-edge lies outside $Z$. The induction bound gives
\[
 \frac{s-|Y|-|Z|ju}{s}\le 1-(j+1)u,
 \qquad u\big(s+j(s-|Z|)\big)\le2Au\le |Y| .
\]
Thus $b$ attempts fail with probability at most
$\exp(-b^2 J/(8A))$. Test each pair of frontiers separately
against the same residual matching. A union bound costs at most
$a^2\exp(-b^2J/(8A))=o(g_z^{-\delta})$.

Each chain through fresh degree-two vertices has uniquely
determined terminal half-edges unless it is an isolated cycle.
For a chain used by a connection give its internal vertices
the label of either terminal. This choice serves every use of
the chain. Concatenate the two tree paths with the connection
and erase any loops. The length is at most
$2\ell+J+1\le(1+12\delta)R_z$ eventually. The error bounds
and the simplicity comparison finish the proof.
\end{proof}

\subsection{From degrees to subdivisions}
\begin{proposition}[Routing by degree rank]\label{prop:rank}
Let $H$ be a simple graph of minimum degree at least two on $k$ vertices. Suppose the
first $k$ vertices in decreasing order of core degree have the arm labelling of
Lemma~\ref{lem:route} with length bound $L'$. Then~\eqref{eq:test} holds, and if the
degree test passes the paths can be taken of length at most $L'$.
\end{proposition}
\begin{proof}
Every subdivision of $H$ lies in the core since it has minimum degree at least two. Its
images of target vertices have at least their prescribed degrees. This proves necessity
without the labelling assumption.

The inequalities in~\eqref{eq:test} say exactly that at each rank the target degree is
at most the core degree. Match vertices by rank, breaking ties arbitrarily. Inject the
edges incident with each target vertex into the arms at its image. Different edges use
disjoint pairs of labels, so their connecting paths have disjoint interiors. Those
interiors avoid all the chosen vertices.
\end{proof}

\begin{proof}[Proof of the main theorem]
Suppose $0<t<\infty$. Then $\eps\sim t n^{-1/D}$, so $g\to\infty$ because $D\ge4$.
Equations~\eqref{eq:precise} and~\eqref{eq:coarse} give~\eqref{eq:regular}
with high probability. There are at least $k$ branch vertices
with high probability. Select the first $k$ in decreasing degree order and use
Lemma~\ref{lem:route} with $\eta=1$. Proposition~\ref{prop:rank} reduces occurrence to
$N_D\ge k$, up to probability $o(1)$. By Proposition~\ref{prop:hist} the count $N_D$ is
within $o(1)$ in total variation of a Poisson variable of mean
\[
 \Lambda_D\sim n\zeta^D/D!\ \longrightarrow\ (2t)^D/D!.
\]
Here the expected total above $D$ in the product law is $O(n\zeta^{D+1})=o(1)$, so the
single coordinate of degree $D$ gives the same limit. This proves~\eqref{eq:er} for
both models. By monotonicity a sequence with limit $t\le0$ is bounded above in
occurrence probability by the limit at each positive time, up to $o(1)$. Send that time
to zero. The analogous lower bound as the comparison time increases gives the value at
$+\infty$.
\end{proof}

\section{Proof of Theorem~\ref{ext:test}. Simultaneous tests and distances}
One labelling handles every target in the size range. For the lower length bound we
must rule out even a single short path between exceptional vertices, including paths
that do not belong to the chosen labelling.

\begin{lemma}[Separation]\label{lem:far}
For regular degrees, the probability of a path of length at most
$(1-8\delta)R_z$ between distinct members of a specified set of at
most $B$ core vertices is $O(g_z^{-\delta/3})$. The set may depend
on the degrees.
\end{lemma}
\begin{proof}
A simple path joining core vertices lies in the core, since its
union with the core has minimum degree two. Put
$J=\lfloor(1-8\delta)R_z\rfloor$ and $L=A-2J-1$.
For each choice of endpoints and initial and final half-edges,
count paths in the pairing by exposing one edge at a time.
After $i$ internal vertices have been chosen, at most
$A+Q-2i-2$ ordered entrance and exit pairs remain at possible
new vertices. Indeed $\sum_v d_v(d_v-1)=A+Q$, and the start
and each used vertex remove at least two. The next partner has
$A-2i-1$ possibilities. Thus each additional internal vertex
costs a factor at most $1+Q/L$ in expectation and the last
pairing costs at most $1/L$. With $x=(1+2\delta)z/2$ we have
$Lz\ge(1-\delta)g_z$, $Q\le Lx$ and
$(1+x)^J\le g_z^{1-6\delta}$ for large $n$. The expected total
number of paths is at most
\[
 \frac{B^4}{L}\sum_{i=0}^{J-1}(1+Q/L)^i
 \le\frac{B^4(1+x)^J}{Lx}\le 2B^4g_z^{-6\delta}.
\]
Apply Lemma~\ref{lem:law} to condition on simplicity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ext:test}]
Proposition~\ref{prop:hist} gives the count comparison. With high probability there are
enough branch vertices for Lemma~\ref{lem:route} with $\lfloor g^\gamma\rfloor$ roots.
Choose these roots by degree rank. Each shorter initial segment inherits the labelling
by erasing labels of unused roots, so Proposition~\ref{prop:rank} gives~\eqref{eq:test}
simultaneously. For the lower bound take the smallest $d\ge3$ with $N_d\le g^\gamma$
after seeing the degrees. The vertices counted at every larger cutoff form a subset.
Lemma~\ref{lem:far} applies. Since $R_\zeta/r\to1$, the inequalities
$12\delta<\eta$ and $8\delta<\eta$ give the claimed lengths. If
$\Lambda_d=O(d+1)$, either $d$ exceeds the high-probability degree bound or
$\Lambda_d=O(\log g)$, so the count condition holds with high probability by the
Poisson comparison. Here $d=3$ is excluded since $\Lambda_3\sim4g/3$.

The bound $\Delta_C=O(\log g)$ excludes larger cliques than the test permits us to
consider, and $N_3\to\infty$ in probability gives a $K_4$ subdivision. This
proves~\eqref{eq:max}. The events $N_d\ge d+1$ are nested in $d$. For all $d\ge4$ the
same total variation error bounds the error in their Poisson approximation. Both
probabilities in~\eqref{eq:uniform} tend to one at $d=3$.
\end{proof}

\subsection*{Two adjacent orders}
Put
\[
 a=\min\{d\ge4:\Lambda_d/(d+1)\le\zeta^{-1/2}\}.
\]
The law of $\tcl(G)$ has total variation distance $o(1)$ from the law
of $a$ plus a Bernoulli variable of parameter
$\Pp\{\Pois(\Lambda_a)\ge a+1\}$. Indeed, shifting the Poisson mass by one gives
$\Lambda_{d+1}\le\zeta\Lambda_d/(d+1)$, hence
$\Lambda_{a+1}\le\sqrt\zeta$. For $a>4$ we have
$\Lambda_{a-1}>a/\sqrt\zeta$. A Poisson variable $X$ of mean
$l>0$ satisfies $l\Pp(X<a)=\E[X\ind_{\{X\le a\}}]\le a$.
For $a=4$ use $\Lambda_3\sim4g/3$. Thus the tails
in~\eqref{eq:uniform} at $d=a-1,a+1$ tend to one and zero,
respectively. The tail at $a$ fixes the split between the two
remaining orders. If $d\to\infty$
and $(\Lambda_d-d-1)/\sqrt{d+1}\to x\in\mathbb R$, the probability
in~\eqref{eq:uniform} tends to the standard normal distribution
function $\Phi(x)$.

\section{Proof of Theorem~\ref{ext:hit}. Arrivals on different scales}

A vertex counted at one time remains in the count at later times. The one-time law
leaves the dependence of successive increments undetermined. We count vertices whose
first contribution falls in a specified interval. We can then remove the bias at a
first arrival by examining one edge deletion.

\subsection{Inserting a vertex}
\begin{lemma}[Joint degree process]\label{lem:joint}
At a finite set of degree and time pairs, the joint count law
converges in total variation to the law in Theorem~\ref{ext:hit}.
This holds both for fixed steps and for independent uniform edge
labels observed at probabilities $p_D(t)=(1+t n^{-1/D})/n$.
\end{lemma}
\begin{proof}
First use independent labels and fixed positive times, distinct
within each degree. Order the observations by increasing degree,
then by time. For large $n$ their probabilities are increasing in
that order. Let $D$ be the largest degree and write $w_D=n^{1-1/D}$.
Denote its observation times by $t_1<\cdots<t_f$. Let $Z$ be the
vector of all counts and $N$ its last coordinate.

Delete a specified vertex $v$. In the remaining graph at each
observation remove the edges internal to its core. The result
is a forest whose trees contain at most one core vertex each.
Indeed a cycle or a path joining two core vertices would already
belong to the core. Call a tree attached if it contains a core
vertex, its root. Let $U$ be the union of attached trees, or
equivalently the union of components with a cycle before removal.
The sets $U$ are nested through time. Write $U_i$ for those
at the observations of degree $D$ and $U_0=\varnothing$.

We need three estimates for this forest. First,
$|U_i|/w_D\to2t_i$ in probability, while $|U|/w_D\to0$ for all
earlier degrees. Second, the largest tree has size $\op(w_D)$
at each observation. Both follow from Lemma~\ref{lem:cyclic}
in Appendix~\ref{app:direct}, since at a degree $d$ observation
the odds parameter on the remaining $n-1$ vertices is
$z\sim2tn^{-1/d}$ and $(n-1)z^3$ grows as a positive power of $n$.
Third, the total size of attached trees with a branch vertex
as root is $\op(w_D)$. Conditional on the exterior, core set and
surplus, the internal graph is invariant under permutations of
the roots by Lemma~\ref{lem:law}. For $S>0$ the expected proportion
of $U$ in those trees is at most $T/S$, because each branch vertex
contributes at least one unit of surplus. Use~\eqref{eq:precise}
and Markov's inequality.

Call a vertex forbidden if it belongs to any such branch-rooted
tree or to any $U$ from an earlier degree. Call two distinct
vertices conflicting if at some observation they belong to
the same exterior tree. With high probability the number of
forbidden vertices and the maximum number of conflicts per
vertex are $o(w_D)$, using deterministic tolerances tending to
zero sufficiently slowly.

Restore $v$ with a fixed neighbour set $F$ throughout the
observations. Suppose $F$ avoids forbidden vertices and conflicts.
At any observation a free tree touches $v$ at most once and
does not enter the enlarged core. In an attached tree only the
path from a contact to the root can enter, and its root, if
contacted, has core degree two before insertion. Thus the only
possible increase in any count at degree at least four is from
$v$. If $|F\cap U|\ge2$ all these paths and $v$ belong to the
enlarged core, by taking their union with the old core.
Consequently $v$ qualifies at degree $D$ precisely when
$|F\cap U|\ge D$, and contributes nothing at earlier degrees.

Consider insertions with exactly $D$ neighbours in $U_f$, all
in $U_i$ but not all in $U_{i-1}$. Put
$a_i=\lambda_D(t_i)-\lambda_D(t_{i-1})$ with $t_0=0$.
On the profiles above, the conditional probability of these
insertions, including the restrictions on $F$, is at least
$(a_i-o(1))/n$. Indeed let $p,q$ be the first and last
observation probabilities over all degrees. There are
\[
 \binom{|U_i|}{D}-\binom{|U_{i-1}|}{D}-o(w_D^D)
\]
permitted choices of the specified neighbours since the loss
is bounded by $O_D(w_D^{D-1})$ times the sum of the forbidden
count and maximum conflict count. Their edges are present
from the start with probability $p^D$. For the other edges
at $v$ exclude a label in $(p,q]$, a further neighbour in $U_f$,
a forbidden vertex, a conflict with a chosen neighbour, or a
conflicting pair of further neighbours. The conditional loss
is at most
\[
 n(q-p)+p\big(|U_f|+o(w_D)\big)+p^2 n\,o(w_D)=o(1).
\]
Different choices are disjoint as the neighbours in $U_f$ are
specified exactly. Use $np\to1$ and $w_D^D=n^{D-1}$.

Let $J_i$ add one at degree $D$ from observation $i$ onwards
and zero elsewhere. Sum the preceding lower bounds over $v$.
A graph with $N=b+1$ is charged at most $b+1$ times, since the
inserted vertex qualifies at the last observation and its first
qualifying index is unique. For any event $E$ on count vectors,
\begin{equation}\label{eq:insertion}
 (b+1)\Pp(N=b+1,Z\in E)
 \ \ge\ \sum_i a_i \Pp(N=b,Z+J_i\in E)-o(1).
\end{equation}
Here the probabilities on the right may use the full graph.
Indeed the old counts are bounded by the new ones in this
coupling, and their marginal laws have identical limits by
Proposition~\ref{prop:hist}. For each fixed integer cutoff the
probability of crossing it therefore tends to zero. Truncate
each count using marginal tightness to see that the vectors
agree with high probability.

For $E$ the whole space the two sides of~\eqref{eq:insertion}
agree up to $o(1)$ by the Poisson limit of $N$, of mean
$\lambda=\sum_i a_i$. Applying the inequality to the complement
therefore gives equality up to $o(1)$ for every $E$.
The proposed limit satisfies this recurrence exactly. For
independent Poisson increments with mass function $p_*$,
$(x_i+1)p_*(x+e_i)=a_i p_*(x)$, and summing over $i$ counts
the final total.

Induct on the observed degrees. For an event concerning only
earlier degrees, iteration gives
$\Pp(N=b,E)=\lambda^b\Pp(N=0,E)/b!+o(1)$ for each fixed $b$.
Summing to a fixed cutoff and then using tightness gives
$\Pp(N=0,E)=e^{-\lambda}\Pp(E)+o(1)$. At total zero all
coordinates of degree $D$ vanish. The induction hypothesis
thus gives the limiting law there. Recurrence~\eqref{eq:insertion}
successively gives it at every finite total. This proves pointwise
convergence to a probability law on a countable space, hence total
variation convergence by restriction to finite sets.

For fixed steps couple by ranking the labels. At a positive
time $t$, the labels at $t\pm h$ bracket the required edge
count with high probability for each fixed $0<h<t$, since
$n^{1-1/d}\gg\sqrt n$. By monotonicity the count is squeezed
between the corresponding observations. The probability of
disagreement tends to zero as $h\downarrow0$, by the limiting
increment law. This covers varying times with positive limits
and repeated times. At zero or negative times use the upper
bound at $h$ and let $h\downarrow0$.
\end{proof}

\subsection{From observations to paths}
For each degree generate the limit process by counting successive
partial sums of independent mean-one exponential variables up to
$\lambda_D(t)$. On the intensity scale the chance of $b$ arrivals
in length $a$ is $e^{-a}a^b/b!$, by integrating the joint density
over the ordered simplex and requiring the next gap to cross the
endpoint. Memorylessness gives independent increments. Different
degrees use independent sequences.

Take an equally spaced grid of positive times ending at $T>0$.
Almost surely, for all sufficiently fine grids the limit has zero
counts at the first time, no change in the last cell, and at most
one jump over all degrees in any other cell. Indeed there are only
finitely many jumps, none simultaneous and none at $0$ or $T$.
By Lemma~\ref{lem:joint} the grid vectors can be coupled to agree
except on a set of probability $o(1)$ at each fixed mesh. Use
the respective conditional distributions given these discrete
vectors. On agreement and the stated limit event, monotonicity,
right continuity and integer values force exactly the same sequence
of jumps in the same cells. Both paths are zero up to time zero.
An increasing piecewise linear map fixing $0,T$ and taking each
jump time to its partner has displacement at most the mesh.
Extend it by the identity on negative times.

Equivalently, for each $\rho>0$ and all large $n$, every event
of orderings has probability at most $\rho$ plus the probability
of a measurable set of limit paths matching some ordering in that
event within displacement $\rho$. Take good grid vectors achieved
by the event and exclude the null set of irregular clocks.
Applied to preimages of closed sets, this gives the closed-set
criterion for joint $J_1$ convergence by letting $\rho\downarrow0$.
Restriction to a smaller compact interval is continuous at paths
without endpoint jumps, a probability-one event.

\subsection{Bias at a first arrival}
\begin{lemma}[Pivotal edges]\label{lem:pivot}
Fix $D\ge4$ and a demand $b\ge1$. An edge is pivotal if deleting
it changes the truth of $N_D\ge b$. For a regular list with
$\Delta_C\le D$, the conditional second moment of the number
of pivotal edges is $O_D(b^2/z^2)$.
\end{lemma}
\begin{proof}
There is nothing to prove if $N_D<b$. Choose $b$ degree-$D$
vertices by their labels. Suppress the degree-two vertices
in the pairing by following each branch half-edge through
degree-two vertices until meeting another branch half-edge.
This gives a matching of the $K$ branch half-edges, the kernel.
Isolated cycles play no role. Mark every half-edge at a chosen
vertex and at its kernel neighbours, at most $bD(D+1)$ marks.

In a simple realization a pivotal edge must lie on a chain with
a marked end. Indeed deleting an edge off the core leaves the
core intact. Breaking a chain between distinct branch vertices
removes one incidence at each, leaving them with degree at least
two. Breaking a kernel loop removes two incidences. Only at a
cubic vertex can this force further peeling, and then the one
remaining chain is lost, removing one incidence at its other
end. In each case the stated remaining subgraph has minimum
degree two. Without a marked end every chosen vertex keeps
degree $D$.

In a uniform pairing a chain starting from a fixed branch
half-edge has conditional probability at least $(K-1)/A$ of
ending at each exposure, since the other $K-1$ branch half-edges
are still available. Its length therefore has second moment
$O((A/K)^2)$. Given the entire kernel matching, the conditional
second moments are equal for all starting branch half-edges.
One can exchange any two pairs or reverse a pair, fixing all
degree-two half-edges. This permutes the full pairings over
the specified matching and carries the chain lengths with the
labels. Thus even though the marks depend on the kernel,
Cauchy–Schwarz conditional on the kernel and then averaging
bounds the second moment of the sum of marked lengths by
$O((bD(D+1)A/K)^2)$. Use $A/K=O(1/z)$ and condition on
simplicity by Lemma~\ref{lem:law}.
\end{proof}

For a set $I$ of demands and a window $W$ of integer steps at least $n/2$, consider
events $A_m$ (good profiles) and $B_m$ (failure), each determined by $G_m$. Let
$P_{m,b}$ count the edges pivotal for $N_D\ge b$. The probability that some $b\in I$
first succeeds at an $m\in W$ where both $A_m$ and $B_m$ occur is at most
\begin{equation}\label{eq:reverse}
 \sum_{b\in I}\sum_{m\in W}
 \frac{\sqrt{\E[P_{m,b}^2\ind_{A_m}]}\,\sqrt{\Pp(A_m\cap B_m)}}{m}.
\end{equation}
Indeed the last edge given $G_m$ is uniform among its $m$ edges, and monotonicity makes
the conditional probability of first success $P_{m,b}/m$. Multiply by the indicators
and apply Cauchy–Schwarz. In particular, uniform bounds $U^2$ on the expectations and
$v$ on the probabilities give an upper bound $2|I||W|U\sqrt v/n$.

\begin{proof}[Proof of Theorem~\ref{ext:hit}]
The inequalities $\sigma_{D,b}\le m_D(t)$ and $N_D(G_{m_D(t)})\ge b$ are equivalent.
Hence the process limit gives the joint distribution of the rescaled count arrivals by
testing simultaneous upper tails. The time change $t\mapsto\lambda_D(t)$ on the
positive axis and the exponential waiting times of a rate-one Poisson process give the
stated gamma variables.

Fix one target $H$ and put $b=h_D(H)>0$. Necessity in~\eqref{eq:test} gives
$\tau_H\ge\sigma_{D,b}$ deterministically. Given $\xi>0$, choose $0<t_-<t_+<\infty$ so
that the probability of missing $\sigma_{D,b}$ in $[m_D(t_-),m_D(t_+)]$ is at most
$\xi+o(1)$. At the upper endpoint we have $N_D\le B$ with probability at least
$1-\xi-o(1)$ for a sufficiently large constant $B$, and $\Delta_C\le D$ with high
probability. At the lower endpoint $N_{D-1}\ge |V(H)|$ with high probability. These
degree bounds follow from Lemma~\ref{lem:profile} and Proposition~\ref{prop:hist} and
persist in the required direction throughout the interval.

Uniformly on this interval, the estimates~\eqref{eq:regular} hold with high probability
at $\eps=2m/n-1$. Use Lemma~\ref{lem:profile} and~\eqref{eq:coarse} on a fixed finite
grid of positive times
and interpolate by monotonicity. Letting the mesh go to zero gives deterministic
relative tolerances tending to zero by diagonal choice. Let $A_m$ specify these
estimates and the preceding degree bounds at $m$.

For $B_m$ take failure of the labelling of Lemma~\ref{lem:route} on the first $|V(H)|$
roots, with ties broken by labels and $\eta=1$. This is an event of the core alone,
since it asks for existence of paths and labels. Uniformly on $W$ we have $\Pp(A_m\cap
B_m)=o(1)$ by conditioning on the degrees. By Lemma~\ref{lem:pivot}, $U=O(n^{1/D})$
suffices in~\eqref{eq:reverse}. Since $|W|=O(n^{1-1/D})$, the resulting bound is $o(1)$
for $I=\{b\}$. At first success every lower degree test holds as well, so
Proposition~\ref{prop:rank} supplies the desired subdivision. Let $\xi$ decrease to
zero and take a union bound over the fixed family.
\end{proof}

\section{Proof of Theorem~\ref{ext:grow}. Growing targets}

The probability cost of the path estimates must be small enough
to sum over demands. Write $B_0=\lfloor n^\alpha\rfloor$ and
$\delta=\min(\eta,1)/16$. At step $m$ put
$z_m=2(2m/n-1)$. Consider all steps in
\[
 W=\{m:l<z_m\le u\},\qquad
 l=n^{(-\alpha-1)/D},\qquad u=n^{(3\alpha/2-1)/D}.
\]
Here $u/l\le n^\alpha$ and $g_*=nl^3=n^{1-3(1+\alpha)/D}$.
In particular $g_*\ge n^{24\alpha/\delta}$ since
$32\alpha D\le(D-3)\delta$ and $\delta\le1/16$.

\begin{lemma}[Simultaneous profiles]\label{lem:long}
With high probability all arrivals $\sigma_{D,b}$ for
$1\le b\le B_0$ occur in $W$. Throughout $W$ the profiles
are regular at $z_m$, $\Delta_C\le D$, $N_{D-1}\ge B_0$ and
$N_D\le\lfloor(nz_m^3)^{\delta/16}\rfloor$.
\end{lemma}
\begin{proof}
First control $A$ and $T$ on a geometric grid in $[l/2,2u]$
of fixed ratio $1+\nu$, with $\nu>0$ sufficiently small
depending on $\delta$. Include the endpoints. At each grid
point $x$ take independent labels at odds
$w=x/(n(1-e^{-x}))$. The number $m$ of selected edges
satisfies $|z_m-x|\le\nu x$ except with probability
$O_\nu(1/(nx^2))$, by the expansion of $nw$ and Chebyshev's
inequality. Lemma~\ref{lem:direct} gives
$A/(nx^2)$ and $6T/(nx^3)$ within $\nu$ of one except
with probability $O_\nu((nx^3)^{-1/2})$, by its central
exponential moment and its bound outside the center.
The sum over $O_\nu(\log n)$ sites tends to zero.
All samples are prefixes of the same uniform order. For any
$z_m$ in the window take sites just below $z_m/(1+\nu)$
and just above $z_m/(1-\nu)$. Monotonicity places both ratios
at $z_m$ within $O(\nu)$ of one. Choose $\nu$ to give errors
at most $\delta/200$.

At a deterministic step with $z_m\sim n^{(\theta-1)/D}$,
the Poisson mean for $N_d$ is asymptotic to
$n^{e_d(\theta)}/d!$ with $e_d(\theta)=1+d(\theta-1)/D$.
Take the steps immediately outside the window at either end.
By Proposition~\ref{prop:hist}, at the left $N_D=0$ with high
probability, and $N_{D-1}\ge B_0$ if $D>4$ since
$e_{D-1}(-\alpha)>\alpha$. At the right we have
$B_0\le N_D\le n^{7\alpha/4}$ and $N_{D+1}=0$ with high
probability, since $e_D(3\alpha/2)=3\alpha/2$ and
$e_{D+1}(3\alpha/2)<0$. The same estimates hold at the
last step inside the window. Rounding changes $z_m$ by at most
$4/n=o(l)$. This brackets every required arrival.

At the right endpoint $N_4=\op(g_*)$ since
$e_4(3\alpha/2)<e_3(-\alpha)$ by $9\alpha<1$.
Thus uniformly throughout $W$ we have
$N_3=T+o(g_*)$ and $Q=3T+o(g_*)$ with high probability,
using the degree cap. This also gives the lower supply for
$D=4$. Finally
$g_*^{\delta/16}\ge n^{7\alpha/4}$ follows from
$28\alpha D+3\alpha\delta\le(D-3)\delta$.
These estimates imply~\eqref{eq:regular} and the stated
bounds on the supplies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ext:grow}]
For $A_m$ in~\eqref{eq:reverse} impose the degree and profile
conditions of Lemma~\ref{lem:long} at that step. For $B_m$ take
failure of the labelling on the first $B_0$ roots in degree order
or a path of length at most $(1-8\delta)R_{z_m}$ between distinct
degree-$D$ vertices. By Lemmas~\ref{lem:route} and~\ref{lem:far},
$\Pp(A_m\cap B_m)=O(g_*^{-\delta/3})$ uniformly.
Lemma~\ref{lem:pivot} gives $U=O_D(B_0/l)$ in~\eqref{eq:reverse}.
Since $|W|=O(nu)$, the total error over the demands is
\[
 O_D(B_0^2 (u/l)g_*^{-\delta/6})=O_D(n^{-\alpha}).
\]
At the arrival for demand $b$, every target with $h_D(H)=b$
satisfies the degree inequalities. Proposition~\ref{prop:rank}
supplies the paths, and necessity excludes earlier occurrence.
Any path representing an edge between degree-$D$ vertices has
both ends at degree $D$ in the core, so the separation estimate
applies to every such path. Throughout the window,
$R_{z_m}/r=1+\log 8/\log(n(z_m/2)^3)\to1$ uniformly.
This gives both length conclusions.

Finally let $b\to\infty$ and test the integer step just below excess $a_b(1+x/(D\sqrt
b))$ for fixed $x\in\mathbb R$. At that step
\[
 \Lambda_D=\frac{n(2\eps_m)^D}{D!}(1+O(\eps_m))
          =b+x\sqrt b+o(\sqrt b).
\]
Indeed $a_b\sqrt b\to0$ and $\sqrt b/(na_b)\to0$ by $\alpha\le1/(2(D+1))$.
Proposition~\ref{prop:hist} and the Poisson central limit theorem give $\Pp(N_D\ge
b)\to\Phi(x)$. Equality of the first steps with high probability
gives~\eqref{eq:normal}.
\end{proof}

\section{Discussion}

\subsection{Mathematical implications and limitations}
The degrees lost in peeling the graph explain why the maximum degree of $G$ is a poor
guide near $p=1/n$. At a $K_5$ threshold even the supply of degree-four vertices in the
core is random on a bounded scale. Yet each incidence at the selected degree-four
vertices can be used on a path of essentially the ordinary distance scale. The last of
the required vertices determines the arrival time.

The assumption of minimum degree two keeps an entire target inside the core. For trees
or graphs with pendant trees, the deleted vertices can supply parts of a subdivision.
The comparison in~\eqref{eq:test} would miss those possibilities. The exponents in
Theorems~\ref{ext:test} and~\ref{ext:grow} come from controlling discarded branches and
the bias of a first arrival. It is unclear how close they are to optimal.

\subsection{Open questions and promising directions}
How large can a target be before a degree comparison ceases to suffice for every target
of that order? A disjoint union of triangles needs a different cycle for each triangle,
and disjointness limits how many long cycles fit. Determining the cutoff even for
targets of bounded degree would require accounting for the total space used by the
paths. The separate trees grown here reserve many more vertices than the final paths
use.

What is the joint law of the shortest possible lengths at the first appearance of a
fixed clique? A connection meeting the leading length bound may use the same arm as
another short connection. To study the fluctuations one would have to keep the
individual connection times and optimize the assignment of incident edges to arms.
Keeping the overlaps between breadth-first searches may help compare the assignments.

\subsection{AI usage}
AI systems conducted the literature search, developed the mathematical arguments, wrote
the manuscript and Lean proofs, and carried out independent reviews and computational
checks. No human verification or understanding of the proofs is claimed.

\subsection{Lean formalization}
The Lean~4 project~\cite{lean} proves the main threshold in both models
and the degree histogram, simultaneous degree test, length estimates,
maximum order and adjacent-order law. It proves equality of the first
steps, the joint law in terms of exponential sums and the normal limit
for growing demands. The process statement uses the measurable event
bound for time changes above. The proof of the fixed-family equality
uses the search in Appendix~\ref{app:arms}.

The passage from that event bound to the named topology, reordering
and restricting observations, conversion from $R_z$ to $r$, and
the quantile and diagonal consequences are deductions in the manuscript.
The comparison of statements in the repository specifies the
normalizations and the correspondence between paths and subdivisions.

\appendix
\section{A direct profile estimate}\label{app:direct}

Fix the number of edges left after peeling. Trees attached to the core
determine how many vertices lie in components with cycles. The remaining
vertices carry an unrooted forest. A bound for each coefficient of the
forest series will allow $n\eps^3$ to diverge arbitrarily slowly.

\begin{lemma}\label{lem:direct}
Let $w=p/(1-p)$ and let $z>0$ satisfy
$c=nw=z/(1-e^{-z})$. Suppose $z\to0$ and $g_*=nz^3$ satisfies
$g_*\to\infty$. For $P\sim\Pois(z)$ put
$s_*=n\Pp(P\ge2)$ and $u_*=n\E(P-2)_+$. In $G(n,p)$,
\[
 S-s_*=\Op(\sqrt{nz}),\qquad T-u_*=\Op(\sqrt{nz^3}).
\]
The probability of $|\sqrt{2w|E(C)|}-z|>z/4$ is $O(g_*^{-1/2})$.
On the complementary event the exponential moment of
$|S-s_*|/\sqrt{nz}+|T-u_*|/\sqrt{g_*}$ with a sufficiently small
absolute exponent is bounded uniformly, with the indicator inside
the expectation.
\end{lemma}

\begin{proof}
Write $m$ for the number of edges in the core,
$x=\sqrt{2mw}$ and $A(r)=e^r-1-r$.
Fix $0<y\le1$, $h\in\mathbb R$, and put
\[
 r=xe^h,\quad L=\frac{y}{w}e^{-2h}A(r),\qquad
 F(h)=c\log(c/y)-c-\frac{c^2}{2}+cy+y-\frac{y^2}{2}
             -\frac{x^2}{2}+y e^{-2h} A(r).
\]
Let $\pi(a,j)=\Pp(\Pois(a)=j)$ and
$B_s(t)=\frac{s}{s+t}\pi((s+t)y,t)$ for $s+t>0$,
with $B_0(0)=1$. We claim
\[
 \E[e^{hT}\ind_{\{|E(C)|=m\}}]
 \le C_1\sqrt n\, e^{F(h)/w}
       \sup_{s,t\ge0}\pi(L,s)B_s(t).
 \tag{A.1}\label{eq:forest}
\]
Here $s,t$ range over integers. The constants in this proof are absolute.

To see this, weight each graph by $w$ per edge. For a fixed core
vertex set of size $s$, the internal simple graphs, including the
factor $e^{hT}$, have total weight at most
\[
 \frac{(2m)!}{2^m m!} w^m e^{h(2m-2s)}
       [v^{2m}]A(v)^s
 \le C_2 e^{-m}\bigl(e^{-2h} A(r)\bigr)^s R_s .
\]
Here $R_s$ is the probability that $s$ independent draws with
probabilities $r^j/(j!A(r))$, $j\ge2$, sum to $2m$.
The inequalities follow by counting ordered, oriented edge lists
and using Stirling's bounds. Indeed $r^{-2m}e^{2mh}w^m=(2m)^{-m}$ when $m>0$. Moreover
$\sum_sR_s\le1$, since positive
partial sums can visit $2m$ at most once. For $m=0$ only $s=0$
contributes and $R_0=1$.

Outside the core, there are trees attached to the $s$ roots and
unrooted tree components. Put $q=ye^{-y}/w$.
The attached forests with $t$ additional vertices have total
weight $s(s+t)^{t-1}w^t$ for $s+t>0$, by the rooted forest
formula. Indeed for $t>0$, choosing the $j$ vertices adjacent to
the roots and inducting on the remainder gives
$\sum_{j=1}^t\binom tj s^j j\,t^{t-j-1}=s(s+t)^{t-1}$
by the binomial theorem. Multiplying by $q^t/t!$ gives $e^{sy}B_s(t)$.
The exponential generating function of unrooted forests at $q$
is at most $\exp((y-y^2/2)/w)$. Indeed the rooted tree series $R$
satisfies $R=q e^{wR}$ and is bounded by $y/w$ by iteration.
The logarithmic derivative of the unrooted forest series is
$R/q\le e^y$. Integration in $y$ gives the bound, including the
endpoint by monotone convergence. Hence the exterior on $n-s$
labels has weight at most
\[
 (n-s)!\,q^{-(n-s)}
        \exp\bigl(sy+(y-y^2/2)/w\bigr)\sup_t B_s(t).
\]
Multiply by $\binom ns(1+w)^{-\binom n2}$ and the internal bound.
Using $(1+w)^{-\binom n2}\le e^{3-nc/2}$ for $c\le2$ and
$n!\le3\sqrt n(n/e)^n$ leaves
$C_1\sqrt n e^{F(h)/w}R_s\pi(L,s)\sup_t B_s(t)$.
This proves \eqref{eq:forest}.

For $0.49z\le x\le3$ take $a=x+(z-x)/32$ and $y=ce^{-a}$.
For small $z$ we have $1+z/2\le c\le1+0.501z$, so $y\le1$.
With $d=x-a$, $H(a)=a+c e^{-a}-c$, the exponent satisfies
\[
 F(0)=cA(d)-\tfrac12(d+H(a))^2\le-z(x-z)^2/1024 .
\]
For details, $H(z)=0$. For $a\ge z$,
$H(a)\ge z(a-z)/3+(a-z)^2/16$, using
$e^{-v}-1+v\ge v^2/8$ on $[0,3]$.
For $z/2\le a\le z$,
$H(a)\le-z(z-a)/5$ by $A(z-a)\le0.55(z-a)^2$.
Thus $dH(a)\ge2zd^2+2|d|^3$, and
$A(d)\le d^2/2+|d|^3/4$ for $|d|\le1$.
For $x<0.49z$ take $y=1$.
Then $F(0)=-(c-1)^3/6+x^3/6+O(z^4)\le-z^3/2000$.
For $x>3$ take $a=x$, $y=ce^{-a}$, giving $F(0)=-H(x)^2/2\le-1/2$.
For $x\ge1/10$ these bounds and~\eqref{eq:forest} give total probability
$O(n^{5/2}e^{-c_2nz})$ for some absolute $c_2>0$.

For $0.49z\le x\le1/10$ we have $1/2\le y\le1$, $1-y\le2x$,
$nx^3\ge1$, and $L\asymp nx^2$ for $|h|\le1$. We claim
\[
 \sup_{s,t}\pi(L,s)B_s(t)=O(1/(n\sqrt x)).
\]

Indeed $\pi(L,s)=O(L^{-1/2})$ by Stirling, with an extra
$O(L^{-2})$ factor outside $[L/2,2L]$ by exponential tilting.
This suffices there since $B_s(t)\le1$ and $(nx^2)^{-5/2}\le1/(n\sqrt x)$ for $nx^3\ge1$.
Otherwise put $K=s+t$. For $4Kx\ge s$,
$B_s(t)=O(x/\sqrt K)=O(\sqrt{x/n})$.
For $4Kx<s$ we have $Ky-t\ge s/2$. With $\alpha=s/(4K)$, write
$\pi(Ky,t)=\pi(Kye^{-\alpha},t)\exp(\alpha t+Ky(e^{-\alpha}-1))$. Bounding
$e^{-\alpha}\le1-\alpha+\alpha^2/2$ gives
\[
 B_s(t)=O\left(\frac{s}{K^{3/2}}e^{-s^2/(16K)}\right)
       =O\left(\frac{\sqrt K}{s^3}\right)
       =O(\sqrt{x/n}).
\]

Here $s\asymp nx^2$ and $K<s/(4x)$ in the last case.

Outside the central range $|x-z|\le z/4$ we have
$x^2\le25(x-z)^2$. Thus for $0.49z\le x\le1/10$ outside this range,
the bound at $h=0$ is
$O((nz)^{-1/2}e^{-mz/12800})$ per $m$.
Summing this geometric bound costs $O(g_*^{-1/2})$.

It remains to exclude very small cores, $x<0.49z$. Set $y=1$.
Let $f_b$ be the weight of unrooted forests on $b$ labels times $q^b/b!$.
Writing $\lambda_j$ for the analogous tree weight, the decomposition
into components and the rooted tree count give
\[
 \sum_{b\ge0}f_b v^b=\exp\Big(\sum_{j\ge1}\lambda_jv^j\Big),\qquad
 j\lambda_j=\frac{j^{j-1}e^{-j}}{w\,j!}\ge\frac1{3w j^{3/2}}.
\]
Indeed a tree with a specified root is an attached forest with $s=1$.
The lower bound follows from Stirling's inequality. Put
$k=\lfloor n^{2/3}/4\rfloor$, so $j\lambda_j\ge1$ through $j=k$
as $nw\le2$. Factor out $\exp(\sum_{j\le k}v^j/j)$. Each of its
coefficients is at most one, by comparison with $1/(1-v)$.
The remaining series has nonnegative coefficients summing to at most
$\exp(1/(2w)-\sum_{j\le k}1/j)$. Therefore
\[
 e^{-1/(2w)} f_b\le \frac1{k+1}\le4n^{-2/3}.
\]
The attached factor $B_s(t)$ sums to at most one by the same
rooted series estimate raised to the power $s$.
In the exterior convolution we may thus replace $\sup_t B_s(t)$
in~\eqref{eq:forest} by $4n^{-2/3}$. At $h=0$, $L=A(x)/w\ge m$,
so the Poisson atom is $O((m+1)^{-1/2})$. Summing over $m\le nz^2$
bounds the probability of this region by
$O(g_*^{1/3}e^{-g_*/4000})$.

Finally, put $M_*=z^2/(2w)=s_*+u_*/2$. The derivative at $h=0$ of
$e^{-2h}A(xe^h)$ is $J(x)=x(e^x-1)-2A(x)$.
Since $J'(x)=O(x^2)$ near zero, $J(x)=O(x^3)$ and the second
derivative in $h$ is $O(z^3)$ uniformly for $|h|\le1$ in the
central range. Also $ce^{-z}J(z)=wu_*$. The mixed error
$O(z^2|x-z||h|)$ is absorbed into half the quadratic loss and
$O(z^3 h^2)$. Therefore
\[
 F(h)/w-hu_*\le -c_1(m-M_*)^2/(nz)+C_3 g_*h^2 .
\]
Taking $h=\pm1/\sqrt{g_*}$ in \eqref{eq:forest} and summing over central
$m$ gives a bounded exponential moment there for
$|m-M_*|/\sqrt{nz}+|T-u_*|/\sqrt{g_*}$. Indeed the prefactor is
$O(1/\sqrt{nz})$ and the Gaussian sum is $O(\sqrt{nz})$.
The identity $S=m-T/2$ gives the asserted bounds.
\end{proof}

\begin{lemma}[Components with cycles]\label{lem:cyclic}
Under the hypotheses of Lemma~\ref{lem:direct} suppose further
that $nz^3/\log n\to\infty$. Then the union $U$ of components
containing cycles has size $(1+\op(1))nz$. After removing the
edges internal to the core, the largest tree has size $\op(nz)$.
\end{lemma}
\begin{proof}
For a tree with a specified root and $t$ other vertices,
orient edges toward the root. At most $(t+1)^t$ parent maps
are possible. All edges touching the nonroots are specified,
where the root is chosen in the core if the tree meets it.
Summing over choices for fixed root and size costs at most
\[
 \binom{n-1}t(t+1)^t w^t(1+w)^{\binom{n-t}2-\binom n2}
 =e\pi(t+1,t)\prod_{j=1}^t
 \big[u_j e(1+w)^{-(n-j)}\big],\quad u_j=(n-j)w.
\]
The logarithm of each factor is at most
$2w+\log u_j+1-u_j$. For fixed $0<\theta<1$ and
$j\le1+\theta nz/16$ we have $1+z/4\le u_j\le2$ eventually,
so the last three terms sum to at most $-z^2/128$.
They are nonpositive everywhere. For $t+1>\theta nz$ the
bound summed over sizes and roots is at most
$n^2\exp(5-\theta nz^3/2048)=o(1)$.

For the first assertion retain the attached size $t=|U|-s$
in the count leading to~\eqref{eq:forest}. At $h=0$ the
probability of specified $m,s,t$ is bounded by
$C_1\sqrt n\,e^{F(0)/w}\pi((s+t)y,t)$.
By Lemma~\ref{lem:direct}, $x/z\to1$ and $s/(nz^2)\to1/2$
in probability. Take
$y=c\exp(-x-(z-x)/32)$ in this range. Then $F(0)\le0$ and
$(1-y)/z\to1/2$ in probability. Put $l=s+t$.
When $|l-nz|>\theta nz$, we have $3|l-nz|\ge\theta(l+nz)$.
Restricting both convergences to errors below $\theta/32$ gives
$|t-ly|=|l(1-y)-s|\ge\theta z(l+nz)/8$.
The bound $\pi(a,t)\le\exp(ah^2-h(t-a))$ for $|h|\le1$
with $h=\pm\theta z/16$ of the appropriate sign gives an atom
at most $\exp(-\theta^2nz^3/128)$. This absorbs the polynomial
cost of summing over $m,s,t$.
\end{proof}

\section{A search for paths at fixed degree}\label{app:arms}
For the clique law and the equality of the first steps, we can dispense with lengths.
The following search has an explicit error probability even when the host graph is
drawn from a mixture of fixed edge counts. An arm labelling has the meaning in
Lemma~\ref{lem:route}, with path length bound $n$.

\begin{lemma}[Routing for a bounded maximum degree]\label{lem:arms}
Let $D\ge4$ and $k_0\ge65536(D+1)^4$ be integers.
Under any probability law constant on graphs of the same edge count,
the event
\[
 T\ge k_0^7,\qquad S\ge32,\qquad 160(D+1)T\le S,\qquad
 N_D\ge D+1,\qquad N_{D+1}=0
\]
together with failure of the arm labelling for $D+1$ roots
has probability at most $2^{14}(D+1)^6/k_0$.
In particular, for fixed $D$ and positive time $t$ on the scale of the main theorem,
the probability of $N_D\ge D+1$ and failure tends to zero.
\end{lemma}

\begin{proof}
Fix the core vertices, its edge count, the exterior edges and a feasible
degree list as in the display. The conditional core is uniform on simple
realizations. In the pairing model the probability of simplicity is at
least $1/16$. Indeed, writing $x_i=d_i-2$, the estimates on $\beta$ and $R(x)$ in
Lemma~\ref{lem:law} give
\[
 \frac18-\frac{10\sum_i x_i(x_i+3)}{2S+T}
 \ \ge\ \frac18-\frac{10(D+1)T}{2S+T}\ \ge\ \frac1{16}.
\]
Work first without conditioning. Follow the pairing through vertices
of degree two, continuing at each by its other half-edge. This gives a
pairing of the $K$ branch half-edges, with $K\ge T$. Its law is
invariant under every transposition of these half-edges. Indeed the
transposition commutes with the local steps through vertices of degree
two. After revealing partners adaptively, transpositions of unrevealed
half-edges still preserve the conditional law. Thus each query has a
uniform partner among the other remaining half-edges.

Take $l$ maximal with $l^7\le K$, so $l\ge k_0$ and $K<(l+1)^7\le 128l^7$.
Choose $D+1$ distinct degree-$D$ roots before revealing pairs and reserve their
$A=D(D+1)$ incident half-edges, one per arm. Each arm initially
has that single half-edge as its frontier. All other branch vertices
are free. A query takes a frontier half-edge of the requested arm.
If its partner belongs to a free vertex, assign the vertex to this
arm and add its other half-edges to that frontier. The net gain is
at least one. Otherwise count a collision and discard the exposed
pair. The frontiers remain disjoint, and a collision costs at most
two frontier half-edges in total.

Schedule $4l^2$ queries per arm, then $2l^4$ per arm. Write
$W=A(4l^2+2l^4)$. At each query at most $D(A+W)$ half-edges
are at nonfree vertices, while $K-2W-1\ge K/4$ possible partners
remain. Thus each conditional collision probability is at most
$q=32(D+1)^3/l^3$. Stop the first phase on any collision and the
second on its $l^2$-th collision. The probability of stopping is at
most $4Al^2q+2Al^4q/l^2$ by the conditional expectation bound,
counting zero queries after a stop. For each arm, its frontier size
plus three times the phase's collision count increases by at least
its number of scheduled queries carried out. Thus all required
queries are possible before stopping, and on success all frontiers
have at least $4l^2$ half-edges at the end of the first phase and
at least $2l^4$ at the end of the second.

Conditional on the revealed pairs, consider a specified pair of arms at distinct roots.
Query the first frontier until a partner in the second appears. In the event of no such
hit, at least $l^4$ queries
are possible, each with conditional hit probability at least
$l^4/K$. The miss probability is bounded by
$(1-l^4/K)^{l^4}\le K/(K+l^8)\le128/l$. Use the same partially exposed pairing for the
conditional probability of each bad event. We need not actually reveal one pair of
frontiers before testing another. A union bound over at most $A^2$ choices, including
the stopping probabilities, gives at most $1024(D+1)^6/k_0$.

Each frontier is reached from its reserved root half-edge through
vertices of its arm. Lifting these paths back through suppressed
vertices gives the routing labels. Each suppressed path used within
an arm gets its label, and a path joining different arms can receive
either endpoint label. The labels do not conflict because suppressed
paths are internally disjoint. Removing loops from walks gives simple
paths of length at most $n$. Every root has all $D$ arms and the
maximum core degree is $D$. This supplies the labelling. Conditioning
on simplicity multiplies the bound by at most $16$, proving the finite
claim.

For fixed $k_0$, Lemma~\ref{lem:direct} gives the displayed size and surplus
conditions with probability tending to one at independent-edge times on that scale,
since $nz^3\to\infty$ and $T/S$ tends to zero in probability. Apply the deterministic
part of Proposition~\ref{prop:hist} at $z$ in place of $\zeta$ and then condition on
simplicity as in Lemma~\ref{lem:law}. This gives $N_D\Rightarrow\Pois(\lambda_D(t))$
and $\Pp(N_{D+1}>0)\to0$ since $nz^{D+1}\to0$. The same conclusions at fixed edge
counts follow by the comparison below. Thus we may let $k_0$ tend to infinity.
\end{proof}

For this comparison put independent uniform labels on all potential edges. At $p=(1+t
n^{-1/D})/n$ the random prefix length $L$ satisfies $(2L-n)/n^{1-1/D}\to t$ in
probability by its binomial variance. Conditional on $L$, the prefix is uniform. At any
deterministic step with limiting time $t>0$, compare an increasing event with the
independent-edge events at $t\pm\delta$ for fixed $0<\delta<t$. The prefix order fails
with probability $o(1)$. Letting $\delta\downarrow0$ transfers the continuous tail
limits for $N_D$, $N_{D+1}$ and subdivision occurrence, the latter by the labelling and
Proposition~\ref{prop:rank}. To transfer the size restrictions it suffices to use the
lower endpoint for lower bounds on $S,T$ and the upper endpoint for an upper bound on
$T$. The endpoint comparisons in the proof of the main theorem give all remaining
times.

\subsection{Equality of the first steps}
For~\eqref{eq:hit}, one can weight the search in Lemma~\ref{lem:arms}
directly by the pivotal count. Fix $H$ of minimum degree at least two on $R$ vertices and
write $D=\Delta(H)\ge4$, $b=h_D(H)$ and $d=\max(D,R)$.
For $k_0\ge65536(d+1)^4$ restrict to
\[
 T\ge k_0^7,\quad S\ge32,\quad 160(D+1)T\le S,\quad
 N_{D-1}\ge 2R,\quad N_{D+1}=0,\quad 2S+T\le LT .
\]
At a fixed step the expected number of edges pivotal for $N_D\ge b$, counted only on
this event and on failure to find a subdivision, is at most
\[
 16 \cdot \frac{1024(d+1)^6}{k_0}\,bD(D+1)L .
\]

Indeed we may assume $N_D\ge b$, since otherwise there are no
pivotal edges. Fix the labelled core degrees, the exterior and
the core vertex set. Choose $b$ degree-$D$ roots for the vertices
of maximum degree and distinct remaining roots of degree at
least $D-1$. Allocate an arm to each directed edge of $H$ at
its starting root. There are at most $R^2$ arms, so the search
bound applies with $d$ in place of $D$.

In the unconditioned pairing fix the entire pairing $\mathcal Q$ of the
$K$ labelled branch half-edges after suppression. Break ties by the vertex and
half-edge labels, so that search failure depends only on $\mathcal Q$. Mark all
half-edges at the chosen degree-$D$
roots and at their kernel neighbours, at most $bD(D+1)$ in total.
From each of the $2S+T$ half-edges, follow its pairing edge and
continue through vertices of degree two until reaching a branch
half-edge. Starts on isolated cycles have no such terminal.
Conditionally on $\mathcal Q$ the expected numbers of starts reaching
each terminal are equal. Indeed one can exchange any two pairs
of $\mathcal Q$ or reverse a pair, fixing all degree-two half-edges.
Conjugating the full pairing by such a permutation gives a
bijection preserving $\mathcal Q$ and carrying starts and terminals along
with it. These permutations act transitively on the branch
half-edges. Hence each expected count is at most
$(2S+T)/K\le L$.

In a simple realization each pivotal deletion has an orientation
whose terminal is marked. Otherwise the deletion argument in
Lemma~\ref{lem:pivot}, including the cubic loop case, retains
all incidences at the chosen $b$ roots. Thus we may multiply
the conditional bound on starts by the search failure indicator,
average over $\mathcal Q$ and divide by the probability of simplicity,
at least $1/16$.

On a compact positive window take $L=Cn^{1/D}$. Monotonicity of
size, surplus and degree supplies gives the restrictions throughout
the window with high probability, using the endpoint estimates
for fixed $k_0$ and sufficiently large $C$. For $D=4$ use $T\le DN_3$
under the degree cap. For $D>4$, the preceding degree scale gives the lower supply
bound by comparing with an arbitrarily large fixed positive time at degree $D-1$.
Indeed $n^{1-1/(D-1)}=o(n^{1-1/D})$, and the corresponding Poisson mean tends to
infinity as the comparison time increases. For the remaining conditions compare the
endpoint values of $S$ and $T$ using Lemma~\ref{lem:direct} and the transfer from label
times. The cap $N_{D+1}=0$ comes from the histogram estimate at the upper endpoint.
Given $G_m$, the probability that the step $m$ was pivotal is the pivotal count divided
by $m$. Summing the resulting bound over $O(n^{1-1/D})$ steps gives $O_{H,C}(1/k_0)$ on
the fixed window.
Letting $k_0$ grow and expanding the window proves the equality,
simultaneously for a fixed finite family by a union bound.

\end{document}